%% file: main.tex
\documentclass[12pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{
  pdftitle={Compact subgroup tests and the Baum--Connes map for locally compact groups},
  pdfauthor={Qingyun Zeng},
  pdfsubject={Compact subgroup criteria for the Baum--Connes conjecture with coefficients},
  pdfkeywords={Baum--Connes conjecture with coefficients, reduced assembly, compact subgroups, locally compact groups, crossed products},
  pdflang={en}
}

\newtheorem{thm}{Theorem}[section]
\newtheorem{cor}[thm]{Corollary}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[thm]{Example}
\newtheorem{defn}[thm]{Definition}

\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\numberwithin{equation}{section}

\makeatletter
\AddToHook{env/enumerate/before}{\if@inlabel\leavevmode\fi}
\makeatother

\newcommand{\C}{{\mathbb{C}}}
\newcommand{\R}{{\mathbb{R}}}
\newcommand{\Q}{{\mathbb{Q}}}
\newcommand{\Z}{{\mathbb{Z}}}
\newcommand{\N}{{\mathbb{N}}}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\coker}{{\operatorname{Coker}}}
\newcommand{\spec}{\operatorname{Spec}}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\abs}[1]{\lvert#1\rvert}

\newcommand{\EG}{\underline E}
\newcommand{\one}{\mathbf 1}

\newcommand{\Top}{\mathcal{T}}
\newcommand{\Ana}{\mathcal{F}}
\newcommand{\Def}{\mathcal{D}}

\newcommand{\Ind}{\operatorname{Ind}}

\newcommand{\Kc}{\mathcal K}
\newcommand{\cir}{\mathbb T}
\newcommand{\rt}{\rtimes_{\!r}}
\newcommand{\tens}{\otimes_{\min}}

\newcommand{\unit}{\mathbf{1}}

\newcommand{\loc}{\mathcal H}
\newcommand{\Pow}{\mathcal O}

\makeatletter
\renewcommand{\l@part}{\@tocline{-1}{4pt}{0pt}{}{\bfseries}}
\makeatother

\begin{document}

\title[Compact subgroup tests and the Baum--Connes map]{Compact subgroup tests and the Baum--Connes map\\
for locally compact groups}

\author{Qingyun Zeng}
\address{Department of Mathematics,
  University of Pennsylvania, Philadelphia, PA 19104}
\email{qze@math.upenn.edu}
\thanks{AI tools helped develop the constructions, draft and check proofs, and edit the exposition.}

\date{December 19, 2026}

\input{introduction}
\input{local-arrow}
\input{powers}
\input{compact-tests}
\input{sharpness}
\input{cones}
\input{separation}
\input{kernels}
\input{induction}
\input{probability}
\input{compactification}
\input{subject-index}

\input{references}
\end{document}

%% file: introduction.tex
\begin{abstract}
For each second countable locally compact group \(G\) we give a
countable family of compact subgroups that tests the Baum--Connes
conjecture with coefficients. The conjecture holds for \(G\) exactly
when every separable \(G\)-algebra \(B\) with \(K_*(B\rtimes H)=0\)
for all \(H\) in this family also satisfies
\(K_*(B\rtimes_r G)=0\). Some groups require an infinite family.
We construct a fixed \(G\)-algebra \(N_G\) such that the groups
\(K_*((A\otimes N_G)\rtimes_r G)\) fit into short exact sequences
with the kernels and cokernels of reduced assembly for every separable
coefficient \(A\). We also characterize the existence of rank-one
ghost projections by a condition on probability measures on \(G\).
Under this condition we construct a compact metrizable free
\(G\)-space \(X\) with invariant probability. The reduced assembly
cokernel for \(C(X)\otimes D\) has countably infinite rational
dimension in both degrees for every separable unital \(G\)-algebra
\(D\) whose unit has infinite order in \(K_0(D)\).
\end{abstract}

\maketitle
\vspace{-1.5\baselineskip}
\setcounter{tocdepth}{1}
\begingroup
\fontsize{9.5}{11.3}\selectfont
\tableofcontents
\endgroup
\setcounter{tocdepth}{2}
\newpage

\part{Introduction}
\section{Testing the Baum--Connes conjecture for a fixed group}
\label{sec:intro}

Fix a second countable locally compact Hausdorff group \(G\).
Can we test the Baum--Connes conjecture with coefficients for
\(G\) using a countable family of compact subgroups chosen
before the coefficient is given?

For a separable complex \(C^*\)-algebra \(A\) with a strongly
continuous \(G\)-action consider the reduced Baum--Connes map
\begin{equation}
\label{eq:assembly}
 \mu_i(A):\quad
 \Top_i(A)=\varinjlim_{V\subset\EG G}KK_i^G(C_0(V),A)
   \longrightarrow \Ana_i(A)=K_i(A\rt G).
\end{equation}
Here \(i\) is taken modulo two, \(\EG G\) classifies proper
actions and \(V\) runs over \(G\)-compact proper supports. We
use the usual locally compact second countable supports and
the analytic index given by cut-off and descent
\cite{BCH94,GJV,Valette}. All tensor products of coefficient
algebras are spatial with diagonal action.

The conjecture for \(G\) asserts that \eqref{eq:assembly} is
an isomorphism for every \(A\) in both degrees. There are
counterexamples among discrete groups \cite{HLS}.
Theorem~\ref{thm:tests} gives the following criterion for a
fixed group. Choose a countable family of compact subgroups
as in Section~\ref{sec:countable}. For each separable
\(G\)-algebra \(B\), ask whether vanishing of \(K_*(B\rtimes H)\)
on the entire family forces \(K_*(B\rt G)=0\).

In \emph{The Baum--Connes map with coefficients and free actions}
\cite[Theorem~I and \S6]{FreeActions}, we used a compact open
subgroup to build a separate resolution for each \(A\).
Theorem~\ref{thm:defect} here fixes one tensor factor \(N_G\)
for each \(G\), including groups with no compact open subgroups.
For every \(A\), the exact sequence~\eqref{eq:defect} expresses
\(K_i((A\otimes N_G)\rt G)\) as an extension of
\(\ker\mu_{i-1}(A)\) by \(\coker\mu_i(A)\).

\section{Compact restrictions and rank-one projections}
\label{sec:motivations}

Meyer and Nest \cite{MN} identify assembly with the map induced
by a Dirac morphism. The complementary triangle gives the exact
sequence in Theorem~\ref{thm:defect}. Here we construct \(N_G\)
using tensor powers and identify the assembly map directly.
A topological class represented on a support covered by \(m\)
slices vanishes after \(m\) steps (Lemma~\ref{lem:zero-limit}).
Corollary~\ref{cor:finite-stage} characterizes the assembly image
by vanishing at some finite stage.

If \(K_*(B\rtimes H)=0\) for every compact subgroup \(H\), then
\(\Top_*(B)=0\). This is the type of implication studied by
the going-down method \cite{GoingDown}. We derive it using tensor
powers. The hypothesis concerns ordinary \(K\)-groups of compact
crossed products. Lemma~\ref{lem:countable} reduces the family
of tests to a countable one depending only on \(G\).

For examples where assembly fails, start with the averaging
projection of a connected graph on \(n\) vertices. It has
rank one and diagonal entries \(1/n\), as in \cite{HLS} and
\cite[Theorems~9.3 and 9.12--9.13]{GJV}. In
Section~\ref{sec:inheritance} we use the graphs placed in a
discrete group in \cite[\S\S10--12]{FreeActions}. We also allow
several vertices to have the same image. What matters is the
fraction of the total mass in translates of compact sets.
For nondiscrete groups we replace the point vectors and the
identity coefficient calculation by Haar integrals.
Theorem~\ref{thm:ghost} relates the resulting condition on
measures to the existence of a rank-one ghost projection.
Under this condition Theorem~\ref{thm:free} produces a free
action for which reduced assembly misses infinitely many
rationally independent classes in each degree.

\section{Main results}
\label{sec:results}

\begin{theorem}
\label{thm:defect}
For every \(G\) there is a separable \(G\)-algebra \(N_G\)
and an arrow \(\eta:\C\to N_G\) in \(KK^G\) such that
\(N_G|_J=0\) in \(KK^J\) for all compact \(J\le G\) and
\(N_G\otimes N_G\simeq N_G\) in \(KK^G\). For every \(A\)
there is a natural short exact sequence
\begin{equation}
\label{eq:defect}
 0\longrightarrow \coker\mu_i(A)
 \longrightarrow K_i((A\otimes N_G)\rt G)
 \longrightarrow\ker\mu_{i-1}(A)\longrightarrow0.
\end{equation}
The same construction works in both degrees, integrally and
after tensoring the groups with \(\Q\). The left arrow is
induced by \(1_A\otimes\eta\).
\end{theorem}

\begin{theorem}
\label{thm:tests}
There is a countable family \(\loc\) of compact subgroups
of \(G\) with the following property. Fix \(R=\Z\) or \(\Q\)
and write \(M_R=M\otimes_{\Z}R\). The following are equivalent.
\begin{enumerate}
\item For every \(A\), \(\mu_i(A)_R\) is an isomorphism in
both degrees.
\item For every unital \(A\), \(\mu_0(A)_R\) is surjective.
\item For every \(B\) satisfying
\[
           K_*(B|_H\rtimes H)_R=0 \qquad(H\in\loc)
\]
one has \(K_*(B\rt G)_R=0\).
\end{enumerate}
In \textup{(3)} the local tests may instead be imposed
integrally, even when \(R=\Q\). In general a finite list
cannot replace \(\loc\).
\end{theorem}

In particular compact open subgroups are not needed in
Theorem~\ref{thm:tests}. We next describe a setting in which
the analytic vanishing in \textup{(3)} fails.

\begin{defn}
\label{def:mass}
For \(0<a<1/2\), consider the following condition on \(G\).
There exist Borel probability measures \(\mu_n\) on \(G\)
and a compact symmetric \(K\) containing \(e\) such that
\begin{equation}
\label{eq:diffuse}
     \sup_{x\in G}\mu_n(Cx)\longrightarrow0
                  \qquad(C\subseteq G\text{ compact})
\end{equation}
and, for each \(n\) and all Borel \(E,F\subset G\),
\begin{equation}
\label{eq:contact}
      \mu_n(E),\mu_n(F)\ge a\quad\Longrightarrow\quad
                     E\cap KF\ne\varnothing .
\end{equation}
Write \(\mathrm{M}(a)\) for this condition.
\end{defn}

The two requirements concern different scales.
Equation~\eqref{eq:diffuse} requires small mass on all translates
of each fixed compact set. In \eqref{eq:contact} one compact
set suffices for the one threshold \(a\). The right translates
in \eqref{eq:diffuse} correspond to left displacements in
\eqref{eq:contact}.
For the relation of averaging projections to separation and
expansion on discrete metric spaces see \cite{LNSZ}.

Let \(I=\bigoplus_n C_0(G)\) be the norm-null sum. Consider
separable translation-invariant \(C^*\)-algebras
\[
               I\ \subseteq\ B\ \subseteq\ \prod_n C_0(G)
\]
with strongly continuous diagonal left translation, in the
bounded product. By a \emph{rank-one ghost} we mean here a
projection \(p\in B\rt G\) with rank one in every coordinate
\(C_0(G)\rt G=\Kc(L^2G)\), mapping to zero in
\((B/I)\rt G\).

\begin{theorem}
\label{thm:ghost}
For \(G\) the following are equivalent:
\begin{enumerate}
\item \(\mathrm{M}(a)\) holds for some \(0<a<1/2\).
\item One sequence of measures works for every \(0<a<1/2\),
with \(K\) allowed to depend on \(a\).
\item There is a rank-one ghost for some \(B\) as above.
\end{enumerate}
The endpoint \(a=1/2\) is insufficient. The equivalence is
about existence; the measures in \textup{(2)} may differ
from those initially given in \textup{(1)}.
\end{theorem}

\begin{theorem}
\label{thm:free}
Suppose \(G\) satisfies the equivalent conditions of
Theorem~\ref{thm:ghost}. There is a compact metrizable free
\(G\)-space \(X\) with invariant probability and an invariant
open subspace \(Z\) with the following properties.
\begin{enumerate}
\item For every separable \(G\)-algebra \(D\), the coefficient
\(C_0(Z)\otimes D\) has zero proper assembly source and
zero crossed-product \(K\)-groups for every exact completion
as in Section~\ref{sec:cones}.
\item If \(D\) is unital with \([1_D]\) of infinite order in
\(K_0(D)\), then for both \(A=C_0(Z)\otimes D\) and
\(A=C(X)\otimes D\) we have
\[
  \dim_\Q(\coker\mu_0(A))_{\Q}
     =\dim_\Q(\coker\mu_1(A))_{\Q}=\aleph_0 .
\]
In each degree there is an integral copy of
\(\bigoplus_{k\ge1}\Z\) in the cokernel. Its generators have
representatives with the following property: no nonzero
finite integral combination lifts from the \(K\)-theory
of any of the indicated exact completions.
\item The even representatives can be chosen to pair to zero
with every bounded positive trace. The odd representatives
can simultaneously have zero winding for every continuous
homomorphism \(G\to\Z\).
\end{enumerate}
\end{theorem}

The space \(X\) precedes the choice of \(D\). For any nonempty
compact metrizable \(G\)-space \(W\), evaluation at a point
verifies the unit hypothesis for \(D=C(W)\). The assembly
conclusions thus hold for \(C(X\times W)\). The invariant
probability in the theorem is on \(X\). By projection and
product, \(X\times W\) admits an invariant probability exactly
when \(W\) does. For \(D=\C\)
the coefficient is still \(C(X)\), not the scalar coefficient
in \eqref{eq:assembly}. The classes of
Theorem~\ref{thm:free} do not supply a counterexample to the
version using the minimal exact Morita-compatible completion
\cite{BGW}. No converse to Theorem~\ref{thm:free} is asserted.

\section{Proof strategy}

In \textbf{Part~2} we construct the arrow \(u\), prove the
power bound on each support and obtain \eqref{eq:defect}.
In \textbf{Part~3} we pass to countably many compact tests
and give examples where a shorter list is insufficient.
In \textbf{Part~4} two mapping cones isolate the failure
of excision. We pass from measures to finite matrices and
from matrices to kernels with the correct Haar normalization.
In \textbf{Part~5} we construct the free action and follow
the classes through both cones. A choice of the coefficient
algebra permits us to handle all winding homomorphisms at once.

%% file: local-arrow.tex
\part{A fixed tensor factor for the kernel and cokernel}
\label{part:unit}

\section{An arrow which splits on compact subgroups}
\label{sec:arrow}

Throughout \(G\) is second countable, locally compact and Hausdorff.
We work in the triangulated Kasparov category of separable
\(G\)-algebras, with \(\unit=\C\), \(\Sigma A=C_0((0,1),A)\)
and \(A\otimes B=A\tens B\) with diagonal action. We write
arrows in the order of composition of maps. The functors
\[
 \Top_i(A)=K_i^{\rm top}(G;A),\qquad
 \Ana_i(A)=K_i(A\rt G),\qquad i\in\Z/2,
\]
are homological. For \(\Top\) apply \(KK^G(C_0(V),-)\) to
the distinguished triangle and take the filtered colimit
over proper supports. For \(\Ana\) we use
triangulated descent. Assembly \(\mu_i(A)\) is natural for
\(KK^G\)-arrows: on \(V\) it is the product of the cut-off
class with the reduced descent, and descent preserves products.
We use compatible suspension identifications throughout
\cite{Kas88,Blackadar98,MN}.

Exterior tensoring by a fixed algebra is a triangulated functor
on this category. In particular, tensoring an equivariantly
semisplit extension preserves exactness. We make no such assumption
for arbitrary extensions. We use the proper-coefficient theorem
\cite{CEM,GJV,Valette}: \(\mu_*(P)\) is invertible if \(P\) carries
a nondegenerate equivariant central action of \(C_0(M)\) for a
proper \(G\)-space \(M\). In particular this applies to
\(C_0(M)\otimes A\) without a hypothesis on \(A\).

\subsection{A countable family of manifolds}

\begin{lem}
\label{lem:covergroups}
There are countably many open subgroups \(U\) and compact
\(K_U\subset U\) such that every compact subgroup of \(G\)
is conjugate into some \(K_U\). Each \(U\) has a compact
normal subgroup \(L_U\subset K_U\) with \(U/L_U\) a Lie group.
\end{lem}

\begin{proof}
The component group \(G/G^\circ\) is totally disconnected
and locally compact. By van Dantzig it has a compact open
subgroup \(W\). For a compact subgroup \(J\) of the component
group the orbit of \(W\) under conjugation by \(J\) is finite:
the normalizer of \(W\) is open. Its conjugates have compact
open intersection \(W'\), normalized by \(J\), and \(JW'\)
is a compact open subgroup containing \(J\).
There are countably many compact open subgroups, since each
is a finite union of elements of a countable basis.

Use all their inverse images \(U\) in \(G\). Each is almost
connected. By the Gleason--Yamabe theorem in the almost
connected case \cite{Tao14}, choose \(L_U\) compact normal
with Lie quotient. The almost connected Lie group \(U/L_U\)
has a maximal compact subgroup into which all compact
subgroups are conjugate. Take its inverse image for \(K_U\).
This is compact, and applying the construction to the image
of a compact subgroup of \(G\) proves the assertion.
\end{proof}

Fix one such pair \(U,K=K_U\), and write
\[
 M=U/K,\qquad V_U=T_{eK}M,\qquad
 P_U=C_0(G\times_U TM)=C_0(G\times_K V_U).
\]
Here \(G\times_K V_U\) denotes the quotient with
\([gk,v]=[g,kv]\). The middle identification uses
\(TM=U\times_K V_U\). This is the tangent bundle of a smooth
homogeneous space of the Lie quotient, with \(U\) acting via
that quotient. An isotropy-invariant inner product gives an
invariant complete metric on each homogeneous component.
The induced total space is second countable and proper: it
maps equivariantly to \(G/K\), and \(K\) is compact.

\begin{lem}
\label{lem:dirac}
There is an arrow \(d_U:P_U\to\unit\) in \(KK^G\) whose
restriction to \(K\) has a right inverse in \(KK^K\).
\end{lem}

\begin{proof}
We specify the duality input. On a complete Riemannian manifold
\(M\) with a proper isometric action use the equivariant
Kasparov dual \((C_0(TM),\Theta,D)\) in even degree
\cite{Kas88,EM10}. In this notation
\[
 D\in KK^U_0(C_0(TM),\C),\qquad
 \Theta\in RKK^U_0(M;\C,C_0(TM)),\qquad
 \Theta\otimes_{C_0(TM)}D=1\quad\text{over }M .
\]
In the product we pull \(D\) to \(M\). One can start with
the graded tangent Clifford dual instead. Equivariant vector
bundle Bott periodicity identifies the graded product of
\(C_0(TM)\) and the Clifford section algebra over \(M\) with
\(C_0(M)\) in representable \(KK\). Two copies of the
Clifford bundle are graded Morita trivial by the exterior
algebra of the complexified tangent bundle. Thus the two
models of the dual are equivalent. No orientation of \(M\)
by a \(U\)-equivariant spinor bundle is required.

Restrict the displayed identity to \(K\) and evaluate at its
fixed point \(eK\). This gives \(b\in KK^K_0(\C,C_0(TM))\)
with \(b\otimes D|_K=1\). Use the open-subgroup adjunction
\[
 KK^G(\Ind_U^G C_0(TM),\C)\simeq KK^U(C_0(TM),\C)
\]
and let \(d_U\) correspond to \(D\). The adjunction restricts
a class to \(U\) and precomposes with inclusion of the fiber
at \(eU\). This fiber is an open and closed summand since
\(U\) is open. Thus \(b\) followed by this inclusion gives
the required right inverse.
\end{proof}

\begin{example}
The tangent factor matters even on the line. For \(G=\R\)
and \(K=\{0\}\) one obtains \(C_0(\R\times\R)\), translating
the first coordinate. Replacing it by \(C_0(\R)\) leaves no
possible even right inverse after restriction to \(K\), since
\(K_0(C_0(\R))=0\).
\end{example}

\subsection{A bound on each proper support}

Let \(P=\bigoplus_U P_U\) and let \(d:P\to\unit\) have
components \(d_U\). This countable \(c_0\)-sum is again proper.
Complete the arrow once and for all to a triangle
\begin{equation}
\label{eq:arrow}
       P\xrightarrow{d}\unit\xrightarrow{u}L
                \longrightarrow\Sigma P .
\end{equation}
For each compact subgroup \(J\le G\), \(d|_J\) has a right
inverse by conjugacy and Lemma~\ref{lem:dirac}.
Consequently \(u|_J=0\). For any object \(B\) write
\[
            u_B^m=1_B\otimes u^{\otimes m}:
                 B\longrightarrow B\otimes L^{\otimes m}.
\]
The notation refers to arrows in \(KK^G\), not algebra
homomorphisms.

\begin{lem}
\label{lem:cover}
If a locally compact second countable proper \(G\)-compact
space \(V\) has a cover by \(m\) invariant open subsets each
mapping equivariantly to some \(G/J\) with \(J\) compact, then
\(u_{C_0(V)}^m=0\). Every proper support in the assembly
domain has such a finite cover.
\end{lem}

\begin{proof}
For one such open set \(O\) use its presentation
\(G\times_J S\), where \(S\) is the fiber over \(eJ\).
The projection formula for induction identifies
\(C_0(O)\otimes u\) with the induction of
\(1_{C_0(S)}\otimes u|_J\), which is zero. Here and below
\(C_0(O)\otimes u\) denotes \(1_{C_0(O)}\otimes u\).
We use induction in equivariant \(KK\) and the projection
formula, not a first-variable adjunction for a nonopen \(J\).
On algebra objects the formula sends \(f\otimes a\) to
\(g\mapsto f(g)\otimes g^{-1}a\) in the induced section
model; it is compatible with exterior products on cycles.
Equivalently, for compact \(J\) one can untwist the second
factor and average the first over the right \(J\)-action.
The presentation of \(O\) follows by pulling the equivariant
map back to \(G\), where it is trivial, then dividing by \(J\).

For \(O\) the first open set and \(F=V\setminus O\), the
extension
\(C_0(O)\to C_0(V)\to C_0(F)\)
is equivariantly semisplit. Here are details useful for
noncompact \(G\). Take a completely positive contractive
section \(s\) before averaging, available by commutativity
of the quotient. Choose \(c\in C_c(V)_+\) with
\(\int_G c(g^{-1}v)\,dg=1\), and \(0\le b\le1\) in \(C_c(V)\)
equal to one on \(\supp c\). A section is
\begin{equation}
\label{eq:average}
 S(f)(v)=\int_G c(g^{-1}v)\,
             s\big(b|_F\,(g^{-1}\cdot f)\big)(g^{-1}v)\,dg .
\end{equation}
For \(f\in C_c(F)\), the integration uses only \(g\) for
which \(g(\supp b)\) meets \(\supp f\), a compact range by
properness. The result is continuous and compactly supported.
The normalized positive weights give complete positivity and
contractivity. Restriction to \(F\) gives \(f\), and left Haar
invariance gives equivariance. Extend by density. The extra
cut-off \(b\) ensures decay at infinity.

For brevity put \(B=C_0(V)\), \(Q=C_0(F)\). In the triangle
of this extension \(u_B^1\) vanishes after precomposition
with the ideal inclusion by the one-set calculation.
Exactness in the first variable gives a factorization
\(B\to Q\to B\otimes L\). The remaining \(m-1\) opens
cover \(F\), which is still proper and \(G\)-compact.
By induction \(u_Q^{m-1}=0\), so naturality of \(u^{m-1}\)
gives \(u_B^m=0\). The empty space causes no exception.
Finally the slice description of proper actions
\cite[Definition~5.1]{Valette} gives the invariant open cover,
and compactness of \(V/G\) makes it finite.
\end{proof}

%% file: powers.tex
\section{Tensor powers and the two defects}
\label{sec:powers}

Write \(L_n=L^{\otimes n}\) for \(n\ge0\), with
\(L_0=\unit\), and \(a_n=1_{L_n}\otimes u\). For an algebra
\(A\), let \(A_n=A\otimes L_n\). All the systems below use
the same \(L\) and \(u\), even as \(A\) varies.

\begin{lem}
\label{lem:zero-limit}
If \(x\in\Top_i(A_n)\) has a representative on \(V\) with a
cover of \(m\) sets as in Lemma~\ref{lem:cover}, then the image
of \(x\) in \(\Top_i(A_{n+m})\) is zero. In particular
\[
                  \varinjlim_n\Top_i(A_n)=0 .
\]
\end{lem}

\begin{proof}
Let \(y:C_0(V)\to A_n\) represent \(x\), with degree \(i\).
The image in question is represented on \(V\) by
\[
       u_{A_n}^m\circ y
        =(y\otimes1_{L_m})\circ u_{C_0(V)}^m=0
\]
by the exterior product rule. Here \(u\) has degree zero.
The bound belongs to the chosen support; no uniform bound over
the proper space is needed.
\end{proof}

\subsection{The coefficient}

Define \(N_G\) by a telescope triangle in \(KK^G\)
\begin{equation}
\label{eq:telescope}
 \bigoplus_{n\ge0} L_n \xrightarrow{\,1-s\,} \bigoplus_{n\ge0} L_n
        \xrightarrow{v} N_G \longrightarrow\Sigma\bigoplus_{n\ge0}L_n ,
\end{equation}
where \(s\) sends summand \(n\) to \(n+1\) by \(a_n\).
Put \(\eta=v\iota_0:\unit\to N_G\), using the zeroth inclusion.
Choose a separable representative of the object \(N_G\).
We make no assertion that the arrow \(\eta\) is a unit
homomorphism of algebras.

\begin{prop}
\label{prop:telescope}
For every compact \(J\le G\), \(N_G|_J=0\) in \(KK^J\).
If \(B|_J=0\) in \(KK^J\) for all such \(J\), then
\(1_B\otimes\eta:B\to B\otimes N_G\) is an isomorphism in
\(KK^G\). In particular \(N_G\otimes N_G\simeq N_G\).
For every \(A\) there is a natural identification
\begin{equation}
\label{eq:analytic-limit}
 \Pow_i(A):=\Ana_i(A\otimes N_G)
            \simeq\varinjlim_n \Ana_i(A_n)
\end{equation}
in which \(1_A\otimes\eta\) induces the initial map.
\end{prop}

\begin{proof}
Restriction preserves triangles and coproducts. Each component
of the shift restricts to zero by \eqref{eq:arrow}, so the
restricted telescope is a cone of the identity. If \(B\)
has zero compact restrictions then \(B\otimes P_U\) is zero:
by the projection formula it is induced from
\(B|_{K_U}\otimes C_0(V_U)\). Hence \(B\otimes P=0\).
Tensoring \eqref{eq:arrow} with \(B\) shows that the transition
arrows of the telescope tensored by \(B\) are isomorphisms.
The zeroth inclusion into the telescope of an isomorphism
system is an isomorphism. Indeed, identify the system with
the constant one. On \(\bigoplus B\) let
\(r\iota_n=-\sum_{j<n}\iota_j\) and let \(p\iota_n=1_B\).
Then
\[
 r(1-s)=1,\qquad (1-s)r+\iota_0p=1,\qquad p(1-s)=0.
\]
This is the split triangle with complement \(B\). Apply the
assertion with \(B=N_G\).

Finally reduced crossing preserves countable invariant
\(c_0\)-sums. Finite subsums have the direct-sum regular norm
and truncating the coordinates of a compactly supported
continuous section converges uniformly on its compact support,
hence in integrated norm. Thus \(\Ana_i\) preserves countable
coproducts. Apply it to \(A\) tensored with \eqref{eq:telescope}.
In either degree \(1-s_*\) on the direct sum is injective
by examining successive coordinates starting at zero, and
its cokernel is the direct limit. This gives
\eqref{eq:analytic-limit}.
\end{proof}

\subsection{The comparison with assembly}

\begin{proof}[Proof of Theorem~\ref{thm:defect}]
Write \(f_n:\unit\to L_n\) for the composite of the first \(n\)
arrows, \(f_0=1\). Choose triangles
\[
  \unit\xrightarrow{f_n}L_n\longrightarrow Q_n
                       \xrightarrow{\partial_n}\Sigma\unit,\qquad Q_0=0.
\]
The octahedral axiom for \(f_n,a_n\) gives a map to the next
triangle, identity at the ends, and a triangle
\[
 Q_n\xrightarrow{q_n}Q_{n+1}\longrightarrow
   \Sigma(L_n\otimes P)\longrightarrow\Sigma Q_n,\qquad
       \partial_{n+1}q_n=\partial_n.
\]
We choose one octahedron at a time, before tensoring by \(A\).
Since \(A_n\otimes P\) is a proper coefficient, assembly is
an isomorphism there. Comparing the two long exact sequences
of the last triangle tensored by \(A\), induction from \(Q_0=0\)
shows that assembly is an isomorphism on every \(A\otimes Q_n\).

Take filtered colimits in the two homology sequences of the
triangles for \(f_n\) tensored by \(A\). The relevant part of
the topological row is
\[
 0=\varinjlim_n\Top_i(A_n)\longrightarrow
 \varinjlim_n\Top_i(A\otimes Q_n)
 \xrightarrow{\partial^{\Top}} \Top_{i-1}(A)
 \longrightarrow\varinjlim_n\Top_{i-1}(A_n)=0
\]
by Lemma~\ref{lem:zero-limit}. Transport
\(\varinjlim_n\Ana_i(A\otimes Q_n)\) to \(\Top_{i-1}(A)\)
by the inverse of the assembly isomorphisms just obtained,
followed by \(\partial^{\Top}\). Under this identification
the analytic boundary is \(\mu_{i-1}(A)\) by naturality.
The same holds one degree higher. Thus the analytic limit
row reads
\begin{equation}
\label{eq:five}
 \Top_i(A)\xrightarrow{\mu_i(A)}\Ana_i(A)
 \xrightarrow{\eta_*}\Pow_i(A)
 \longrightarrow\Top_{i-1}(A)
 \xrightarrow{\mu_{i-1}(A)}\Ana_{i-1}(A).
\end{equation}
We used \eqref{eq:analytic-limit} only on the analytic side.
All morphisms are natural in \(A\): the triangles and their
connecting morphisms were fixed at the tensor unit. No
functorial choice of cones is needed. This proves the defect
sequence, and flatness gives its rational form.
\end{proof}

\begin{cor}
\label{cor:finite-stage}
An element of \(K_i(A\rt G)\) is assembled if and only if its
image under \(u_A^n\) is zero in \(K_i(A_n\rt G)\) for some
finite \(n\). The same criterion holds over \(\Q\).
\end{cor}

\begin{proof}
By \eqref{eq:five}, being assembled is equivalent to being
zero in the analytic direct limit of \eqref{eq:analytic-limit}.
In a sequential limit of abelian groups this is the stated
finite-stage condition. Rationalization commutes with the limit.
\end{proof}

\begin{rem}
\label{rem:mn}
In the localization picture of Meyer and Nest \cite{MN}, the
defect sequence is obtained by descending the complement of
a Dirac morphism tensored with \(A\). We record the relation
to that construction. If
\(P'\to\unit\xrightarrow{\eta'}N'\to\Sigma P'\)
is a Dirac triangle, \(N'\) restricts to zero over compact
subgroups and \(P'\) is generated under triangles, countable
coproducts and summands by compactly induced objects. Thus
\(N'\to N'\otimes N_G\) is invertible by
Proposition~\ref{prop:telescope}. Also \(P'\otimes N_G=0\)
by the projection formula on those generators and then
triangulated closure. Hence
\[
              N'\xrightarrow{1\otimes\eta}N'\otimes N_G
                         \xleftarrow{\eta'\otimes1} N_G
\]
is a pair of isomorphisms under the unit. The two composites
from the unit are both \(\eta'\otimes\eta\). In the direct
proof of \eqref{eq:five} we only used the local splitting,
proper-coefficient assembly and homological properties. The
compact-group tests below will be statements about \(K\)-groups,
not categorical triviality of arbitrary restricted coefficients.
\end{rem}

%% file: compact-tests.tex
\part{Testing on compact subgroups}
\label{part:compact}

\section{A countable list}
\label{sec:countable}

Write \(k_i^H(B)=K_i(B|_H\rtimes H)\) for \(H\) compact.
We use either \(R=\Z\) or \(R=\Q\), writing \(M_R=M\otimes_\Z R\).
In this part all groups of values may be tensored with \(R\),
with the same choice throughout an argument.

\begin{lem}
\label{lem:countable}
There is a countable family \(\loc\) of compact subgroups
depending only on \(G\) such that, for each \(i\) separately,
\[
 k_i^H(B)_R=0\quad(H\in\loc)
 \quad\Longleftrightarrow\quad
 k_i^J(B)_R=0\quad(J\le G\text{ compact}).
\]
\end{lem}

\begin{proof}
It suffices by Lemma~\ref{lem:covergroups} to treat the
closed subgroups of one \(K=K_U\). Conjugation accompanied
by the action on \(B\) does not change the tests. Choose
decreasing closed normals \(N_j\) of \(K\), shrinking to the
identity, with \(K/N_j\) compact Lie. For instance take the
kernels of the first \(j\) members of a separating sequence
of finite-dimensional unitary representations, using
Peter--Weyl and second countability. The images are closed
subgroups of finite products of unitary groups.

A compact Lie group \(M\) has only countably many conjugacy
classes of closed subgroups. We recall the short argument.
The space of closed subgroups with the Hausdorff metric is
second countable. Near a given \(H\), every subgroup \(H'\)
is conjugate into \(H\). Indeed the \(H'\)-orbit of \(eH\)
in \(M/H\) is then contained in a sufficiently small ball
for an invariant Riemannian metric. Its invariant probability
has a unique center minimizing mean squared distance: if the
orbit lies in a ball of radius \(\varepsilon\), every minimizer
lies within \(2\varepsilon\) of its center by comparison with
that center. Choose the radius small enough for a strongly
convex ball there on which squared distances to all orbit
points are strictly convex, by normal coordinates. For a
disconnected manifold work in the component of \(eH\),
which is preserved by \(H'\) when its orbit is this small.
In dimension zero the point itself is fixed. The unique
minimizer is \(H'\)-fixed, as required. On the stratum of
subgroups of a given dimension and number of components
subconjugacy implies conjugacy: the identity components
coincide after conjugation and no component can be omitted.
Thus conjugacy classes are open in this stratum. Second
countability and the countably many strata prove the assertion.

Use as tests the inverse images of representatives of all
these classes in every \(K/N_j\). It remains to justify passage
from \(JN_j\) to an arbitrary closed \(J\le K\). We do not
take a limit of group-algebra homomorphisms for arbitrary
subgroup inclusions.

Put \(\mathcal V_K=L^2(K)\otimes\ell^2(\N)\), using the regular
action, and \(E=B\otimes\Kc(\mathcal V_K)\) with diagonal action.
For all closed \(J\le K\),
\begin{equation}
\label{eq:fixed-model}
              K_i(E^J)\simeq k_i^J(B).
\end{equation}
Indeed \(\mathcal V_K|_J\) is an infinite multiple of the regular
representation of \(J\). By Peter--Weyl, restrictions of matrix
coefficients from \(K\) are dense in \(C(J)\), so each \(J\)-type
occurs, and amplification gives infinite multiplicity.
Use the right regular model on \(L^2(J)\). Invariant continuous
\(B\)-valued kernels there have the form
\[
     k(s,t)=\alpha_{s^{-1}}\big(f(st^{-1})\big),\qquad f\in C(J,B).
\]
This follows by evaluating at \(t=e\) after simultaneous right
translation. These are precisely the regular crossed kernels
with Haar probability. Averaging the dense continuous kernels
gives all invariant compacts by closure. Matrix amplification
and stability prove \eqref{eq:fixed-model}.

Now \(E^{JN_j}\subset E^J\) increase with dense union: if
\(x\in E^J\), its average over \(N_j\) is fixed by \(JN_j\)
by normality, and converges in norm to \(x\). Apply continuity
of \(K\)-theory and then flat scalar extension. Each \(JN_j\)
is conjugate to one of the indicated tests. This proves the
nontrivial implication and the reverse is immediate.
\end{proof}

\section{The effect of a space on the compact tests}
\label{sec:compact-tensor}

Call \(B\) \emph{locally zero over \(R\)} if both
\(k_i^J(B)_R\) vanish for all compact \(J\le G\).
The next lemma is about \(K\)-theory alone. In particular we
do not replace rational vanishing by an assertion that a single
integer kills the identity arrow in \(KK\).

\begin{lem}
\label{lem:compact-tensor}
Let \(K\) be compact second countable, \(B\) a separable
\(K\)-algebra locally zero over \(R\), and \(Y\) any second
countable locally compact Hausdorff \(K\)-space. Then
\[
             K_*\big((C_0(Y)\otimes B)\rtimes K\big)_R=0.
\]
\end{lem}

\begin{proof}
\emph{Trivial action on the space.}
For any separable algebra \(D\) with \(K_*(D)_R=0\) we have
\(K_*(C_0(Y,D))_R=0\). For a finite complex this follows
from the open cells by suspension and the ideal sequence.
For a compact metrizable \(Y\), embed in the Hilbert cube.
In the first \(n\) coordinates take the union of closed
dyadic cubes of side \(2^{-n}\) meeting the projected space.
These finite complexes map into one another by coordinate
projection from later to earlier stages. Their inverse limit
is \(Y\) by compactness and the decreasing mesh.
The \(D\)-valued function algebras have limit \(C(Y,D)\):
the images of the later complexes in a fixed one decrease to
the projected \(Y\), giving convergence of the supremum norms,
and functions of finitely many coordinates times elements of
\(D\) span a dense subspace. Apply continuity. For locally
compact \(Y\) use the split evaluation at infinity.
Taking \(D=B\rtimes K\) proves the assertion for a trivial
action on \(Y\), by the product regular representation.

\emph{Action on the space through a compact Lie quotient.}
Suppose \(K\to M\) is onto a compact Lie group and the
action on \(Y\) factors through \(M\). Do not impose this
on the action on \(B\). Induct on the dimension of \(M\)
and then on its number of components, allowing all such \(K\)
and \(B\) at each step. The closed fixed set \(Y^M\) is
handled by the first part. The restriction extension with
\(B\)-valued functions is exact by scalar extension of
functions, density and closed range. Compact crossing is exact.

Every point in the complement has an invariant open neighborhood
mapping equivariantly to \(M/H\) with \(H\) a proper closed
subgroup. For clarity, embed the orbit \(M/H\) in a finite
dimensional orthogonal \(M\)-module. Such an embedding is
given by an orbit of a vector with stabilizer \(H\):
finite-type functions on \(M/H\) separate points by
Peter--Weyl, and the stabilizers of their evaluation vectors
have intersection \(H\). Finite intersections suffice since
compact Lie groups have the descending chain condition on
closed subgroups, by dimension and number of components.
The resulting smooth orbit is embedded by compactness.
Extend its coordinate functions from the original closed
orbit to \(Y\), average the extension to make it equivariant,
and use the tubular retraction of an invariant neighborhood
onto the embedded orbit.

On such an open set and on any invariant open subset of it
we thus have \(K\times_J S\), where \(J\) is the inverse
image of \(H\) in \(K\). The kernel of \(K\to M\) acts
trivially on \(S\). By the projection formula and Green
imprimitivity the crossed group to be computed is
\(K_*((C_0(S)\otimes B|_J)\rtimes J)_R\), zero by induction
for \(J\to H\). The tests on \(B|_J\) hold since all closed
subgroups of \(J\) are among our tests. A proper closed
subgroup of \(M\) has lower dimension or fewer components
at the same dimension. This proves the induction step on
each neighborhood. Cover the complement by countably many
of them. Vanishing passes to finite unions by the
Mayer--Vietoris sequence for sums of ideals, since it holds
on the intersections as well, and then to the union by
continuity. This completes the induction, including finite \(M\).

\emph{General action.}
For compact normals \(N_j\) as in Lemma~\ref{lem:countable},
the subalgebras \(C_0(Y)^{N_j}=C_0(Y/N_j)\) have increasing
dense union by averaging. Apply the preceding step to these
spaces with the original \(B\). Their tensors with \(B\)
have dense union in \(C_0(Y)\otimes B\); reduced crossing
preserves such increasing unions and inclusions. This follows
by regular representations and approximation on compact
supports. Continuity of \(K\)-theory gives the conclusion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:tests}]
Suppose first that \(B\) is locally zero over \(R\).
So is \(P\otimes B\), by restricting to any compact subgroup
and applying Lemma~\ref{lem:compact-tensor} to the spectrum
of the commutative algebra \(P\). Applying the compact tests
to \eqref{eq:arrow} tensored by \(B\), we see that \(L\otimes B\)
is locally zero as well. Hence all \(B_n=B\otimes L_n\)
are locally zero.

We also have \(\Ana_*(P\otimes B_n)_R=0\).
Indeed the direct sum describing \(P\) reduces this to
\begin{align}
\label{eq:green}
 \Ana_*(P_U\otimes B_n)_R
 &\simeq K_*\big((C_0(V_U)\otimes B_n|_{K_U})
                              \rtimes K_U\big)_R=0
\end{align}
by Green imprimitivity \cite{Green} for the induced coefficient and
Lemma~\ref{lem:compact-tensor}. This explains why checking
only \(K_U\) without the smaller subgroup tests need not
justify the computation. No trivialization of its tangent
representation is assumed.

Tensor \eqref{eq:arrow} by \(B_n\). The preceding vanishing
shows that \(B_n\to B_{n+1}\) induces isomorphisms on
\(\Ana_*(-)_R\). Thus the initial map
\(\Ana_*(B)_R\to\Pow_*(B)_R\) is an isomorphism.
By exactness of \eqref{eq:five} in the two degrees this forces
\begin{equation}
\label{eq:source-zero}
                   \Top_*(B)_R=0 .
\end{equation}
One can also use the proper-coefficient theorem in
\eqref{eq:green} and Lemma~\ref{lem:zero-limit} directly.

Consequently universal surjectivity over \(R\) implies
\(\Ana_*(B)_R=0\) on the indicated test class. Conversely
assume this analytic vanishing even just for coefficients
locally zero \emph{integrally}. For any \(A\), the coefficient
\(A\otimes N_G\) has zero compact restrictions in \(KK\),
so is of this kind. We get \(\Pow_*(A)_R=0\), giving the
two isomorphisms by \eqref{eq:five}. The converse from
isomorphisms to surjectivity is immediate. The one-degree
unital test follows by the equivariantly split unitization,
then suspension. All statements concerning the list now
follow from Lemma~\ref{lem:countable}.
\end{proof}

\begin{rem}
The passage to \(\Q\) above uses flatness on abelian groups
and both integral degrees of the same construction. An object
with torsion \(K\)-groups need not have a torsion identity
arrow. For example, take the direct sum of the mapping cones
of the unital maps \(\C\to M_{2^n}(\C)\), \(n\ge1\).
The cone sequence gives zero in degree zero and the direct
sum of \(\Z/2^n\) in degree one. No integer \(m>0\) kills
the identity in \(KK\), since it would then annihilate this
last group.
\end{rem}

%% file: sharpness.tex
\section{Limitations on shortening the list}
\label{sec:sharp}

Here are two reasons for the subgroup quantifiers. The
examples use cones in \(KK\), so we need no realization
of a difference of maps by a single homomorphism.

\begin{example}[A maximal compact subgroup alone]
\label{ex:maximal}
Let \(K\) be cyclic of order six with generator \(r\), and
let \(T\) be the equivariant automorphism of \(C(K)\)
given by right translation by \(r\). Take a triangle
\[
 C(K)\xrightarrow{\,1-T+T^2\,} C(K)
          \longrightarrow B\longrightarrow\Sigma C(K)
\]
in \(KK^K\). Crossing by \(K\) gives the compact operators on
\(\ell^2 K\) at the first two terms. Translation is inner there,
so the arrow is the identity on \(K\)-groups, giving
\(k_*^K(B)=0\). Upon forgetting the action, \(T\) cyclically
permutes the six coordinates of \(\Z^6\). The polynomial
\(1-X+X^2\) vanishes at primitive sixth roots. Thus the
ordinary map has nonzero kernel and cokernel even rationally,
by extension of scalars to \(\C\). In particular the trivial
subgroup test fails.

For a version in which the topological source is nonzero,
put \(G=K*\Z\) and inflate \(B\) along the retraction onto
\(K\). The tree of the HNN description with vertex group
\(K\) and trivial edge group has one vertex orbit and one
edge orbit. Each finite subgroup fixes a nonempty subtree,
so the tree is a classifying proper model. All maximal finite
subgroups are conjugate to \(K\). The vertex coefficient
group vanishes, whereas the relative open edge contributes
\(K_{i-1}(B)\), by open induction and suspension. The pair
sequence gives \(\Top_i(B)\simeq K_{i-1}(B)\), nonzero
rationally. Thus vanishing on maximal compact subgroups
alone does not give \eqref{eq:source-zero}.
\end{example}

\begin{prop}
\label{prop:finite-fail}
For
\[
              G=\R\times\bigoplus_{n\ge1}C_6
\]
no finite list of compact subgroups suffices in general,
even rationally. More precisely, given any such list there
is a separable coefficient \(B\) whose restrictions to the
list are zero objects in equivariant \(KK\), although
\(K_*(B\rt G)_{\Q}\ne0\). The group \(G\) itself satisfies
assembly with coefficients.
\end{prop}

\begin{proof}
A compact subgroup has trivial projection on \(\R\), and
its projection on the discrete factor is finite. Choose a
coordinate \(m\) unused by all subgroups on the list.
For the group in coordinate \(m\) let \(\chi\) be a generating
character and complete the arrow
\[
  \unit\xrightarrow{\,1-\chi+\chi^2\,}\unit
               \longrightarrow B\longrightarrow\Sigma\unit
\]
in \(KK^{C_6}\). On forgetting equivariance the first map is
the identity, so \(B\) is zero in ordinary \(KK\).
Inflate \(B\) along the coordinate projection. Its restriction
to each listed group is the inflation of this zero object
from the trivial group. But on the \(m\)-th group the compact
Green--Julg calculation is multiplication by \(1-\chi+\chi^2\)
on \(R(C_6)=\Z[\chi]/(\chi^6-1)\). Thus
\(K_*(B\rtimes C_6)_{\Q}\ne0\) by the same polynomial calculation.

Write \(\Lambda=\bigoplus_{n\ne m}C_6\). The remaining factors
act trivially. By the product regular representation and
Fourier transform
\[
      B\rt G\simeq (B\rtimes C_6)\otimes C_r^*\Lambda
                                  \otimes C_0(\R).
\]
The unit inclusion of the middle factor splits by the trivial
character, since \(\Lambda\) is abelian. Suspension thus gives
the required nonvanishing. Finally \(G\) is second countable
and abelian, hence amenable. We use here the standard theorem
of Higson and Kasparov for groups with the Haagerup property,
in particular second countable amenable groups \cite{HK,GJV}.
Consequently the proposed finite test for analytic vanishing
would fail even for a group satisfying assembly.
\end{proof}

The first example tests the difference between two families
of compact subgroups of one group. The second chooses a new
coefficient \emph{after} the finite list is specified. Neither
example contradicts the countable criterion.

%% file: cones.tex
\part{A measure criterion for a missing class}
\label{part:measure}

\section{The defect of an extension}
\label{sec:cones}

Let \(f:A\to B\) be an equivariant homomorphism, possibly
degenerate. In this part use the concrete cone
\[
 C_f=\{(a,h)\in A\oplus C_0([0,1),B):h(0)=f(a)\}.
\]
Write \(A_r=A\rt G\), and \(A_\nu=A\rtimes_\nu G\) for a
functorial crossed product lying between full and reduced.
When we specify an \emph{exact} \(\nu\) we require that it
preserve all equivariant short exact sequences and be
functorial for all equivariant homomorphisms.

\begin{lem}
\label{lem:cones}
For reduced crossing and for each such exact \(\nu\),
crossing the cone gives the cone of the crossed map.
\end{lem}

\begin{proof}
For a locally compact interval \(J\) with trivial action,
\(C_0(J,B)_r=C_0(J,B_r)\) by evaluating the regular
representation in each fiber. Finite sums of scalar functions
on \(J\) times elements of \(C_c(G,B)\) are dense on both
sides. Here uniform approximation of a section on a common
compact support suffices by the integrated \(L^1\) bound.
Reduced crossing preserves inclusions, since restricting a
faithful coefficient representation to the essential subspace
of a subalgebra gives a faithful representation of it, and
the orthogonal complement contributes zero. It also preserves
direct sums. Thus \((C_f)_r\) embeds in \(C_{f_r}\).
A pair \((a,(1-t)f_r(a))\) is in its range, first for
\(a\in C_c(G,A)\) by lifting the continuous coefficients, then
by density. The remainder of any pair is in \(\Sigma B_r\),
in the image by the interval formula.

For \(\nu\), the full interval formula follows from the
universal property and nuclearity of \(C_0(J)\).
Its central nondegenerate \(C_0(J)\)-action descends to the
\(\nu\) quotient. Scalar functions vanishing at \(t\) generate
the image of the crossed ideal with coefficient
\(C_0(J\setminus\{t\},B)\), first in the full algebra and then
by taking images in the quotient. Exactness identifies the
fiber with \(B_\nu\). The norm is the supremum of the fiber
norms, by irreducible representations and centrality, so
the same density argument proves the interval formula.
Now the two coordinate maps compare the crossed extension of
\(\Sigma B\to C_f\to A\) to the extension for \(C_{f_\nu}\).
The maps on ideal and quotient are isomorphisms and so is
the middle map.
\end{proof}

Consider any equivariant extension and the two cones
\begin{equation}
\label{eq:two}
\begin{gathered}
 0\longrightarrow I\xrightarrow{\iota} B\xrightarrow{q} Q
 \longrightarrow0,\qquad C=C_q,\\
 j:I\longrightarrow C,\qquad j(a)=(\iota(a),0),\qquad F=C_j.
\end{gathered}
\end{equation}
See \cite[Theorem~9.13 and Lemma~9.16]{GJV} for the
double cone in the case of trivial actions.

\begin{prop}
\label{prop:cone}
One has
\[
 \Top_*(F)=0,\qquad K_*(F_\nu)=0\quad(\nu\text{ exact}),\qquad
            \Ana_*(F)\simeq\Pow_*(F).
\]
There is an exact segment
\begin{equation}
\label{eq:loop}
 K_i(I_r)\xrightarrow{(j_r)_*}K_i(C_{q_r})
    \xrightarrow{\ell} K_{i+1}(F_r)
    \longrightarrow K_{i+1}(I_r)
\end{equation}
where \(\ell\) is suspension followed by inclusion. In particular
a subgroup detected injectively by evaluation to
\(K_i(B_r)/\im(\iota_r)_*\) survives under \(\ell\).
\end{prop}

\begin{proof}
For an exact crossing, projection from the crossed first cone
to the path coordinate is onto: lift the initial value using
\(q_\nu\). Its kernel is precisely the crossed copy of \(I\).
The path algebra is contractible by moving \(t\) to
\(s+(1-s)t\), extending paths by zero at \(1\). Thus the crossed
\(j\) induces an isomorphism on \(K\)-theory, and its cone has
zero \(K\)-groups by Lemma~\ref{lem:cones}. This applies also
on restriction to each compact subgroup since compact crossing
is exact. Hence \(F\) is locally zero integrally; apply
\eqref{eq:source-zero} and \eqref{eq:five}.

For reduction by \(G\), apply the ordinary cone sequence to
\(j_r\), using Lemma~\ref{lem:cones} twice. The sign of the
suspension boundary does not affect the image of \((j_r)_*\).
Evaluation carries \(j_r\) to \(\iota_r\), as required.
\end{proof}

\begin{cor}
\label{cor:excision}
For this particular extension and either ring \(R\),
\(\Pow_*(j)_R\) is an isomorphism if and only if
\(\Ana_*(j)_R\) is. Thus the two functors have exactly the
same excision test on each coefficient extension.
\end{cor}

\begin{proof}
Each is an isomorphism precisely when its functor vanishes in
both degrees on \(F\), by the triangle of \(j\). Use
Proposition~\ref{prop:cone}. This does not identify an arbitrary
tensored algebra extension with an exact sequence.
\end{proof}

%% file: separation.tex
\section{From one separation estimate to a spectral gap}
\label{sec:separation}

Fix a compatible proper right-invariant metric on \(G\).
Such a metric exists by Struble's theorem \cite{Struble}, by inversion of a
left-invariant one. Write \(D_R\) for the closed radius \(R\)
ball at the identity. Thus a closed ball about \(x\) is \(D_Rx\).
The hypotheses of \eqref{eq:diffuse} and \eqref{eq:contact}
are independent of this choice.

\begin{prop}
\label{prop:prune}
Suppose the measures of Theorem~\ref{thm:ghost} exist for some
\(0<a<1/2\). There are finite \(1\)-separated sets \(U_n\subset G\)
and positive matrices \(T_n\) on \(\ell^2(U_n)\) satisfying
\begin{equation}
\label{eq:uniform}
 \begin{gathered}
  \spec T_n\subset\{0\}\cup[\delta,M],\qquad
  (T_n)_{xy}=0\ \text{if }xy^{-1}\notin H,\\
  \ker T_n=\C w_n,\qquad \norm{w_n}_2=1,\qquad
  \max_{x\in U_n}\abs{w_n(x)}^2\longrightarrow0 ,
 \end{gathered}
\end{equation}
with one \(\delta>0\), \(M<\infty\) and symmetric compact \(H\ni e\).
\end{prop}

\begin{proof}
\emph{Discretization.}
Choose a maximal \(1\)-separated set \(\mathcal V\) in \(G\).
It is countable by separability. Enumerate it and send a point
to the first center within distance \(2\). This Borel map \(z\)
gives discrete laws \(m_n=z_*\mu_n\) with
\[
      \sup_x m_n(Cx)\le \sup_x\mu_n(D_2 Cx)\longrightarrow0
          \qquad(C\subset G\text{ compact}).
\]
In particular the maximal atom goes to zero. For \(K\) as
in \eqref{eq:contact} choose \(K\subset D_R\).
Join distinct centers at distance at most \(R+4\). There is
a uniform degree bound \(D\ge1\), by translating a ball to
the identity and covering \(D_{R+4}\) by finitely many balls
of radius \(1/3\). Any disjoint sets of centers each of
mass at least \(a\) are joined by an edge: apply
\eqref{eq:contact} to their inverse images.

\emph{Keeping a piece of positive mass.}
Fix \(n\), write \(m=m_n\), and \(m_x=m(\{x\})\). Set
\[
 t=\frac{1-2a}{4},\qquad L=1+\lceil\log_2(1/t)\rceil,\qquad
 h=\frac{t}{2L}.
\]
Choose a finite set of positive atoms of mass \(s\ge1-t\).
Keep its induced edges and give each edge \(xy\) the
weight \(c_{xy}=\min(m_x,m_y)\). For disjoint sets \(A,B\)
let \(c(A,B)\) be the total weight joining them. We claim
there is a subset \(U\) of mass at least \(t\) such that
\begin{equation}
\label{eq:cut}
       c(A,U\setminus A)\ge h\,m(A)
          \quad\text{if }0<m(A)\le m(U)/2 .
\end{equation}

For each piece of mass at least \(t\), retain it if it
satisfies \eqref{eq:cut}; otherwise split it along a violating
cut. Suppose all final pieces have mass less than \(t\).
The total weight of edges between different final pieces is
at most \(hLs\le t/2\). Indeed each such edge is counted at
its first separating cut. Charge \(h\,m(A)\) there to the
vertices on its smaller side \(A\). At the \(j\)-th charge
to one vertex its parent piece has mass at most
\(2^{-(j-1)}s\) but at least \(t\). Thus each vertex pays
at most \(L\) times. All splitting terminates by finiteness.

Collect final pieces until their combined mass first reaches
\(a+t\). Their mass is less than \(a+2t\), and the complement
has mass at least \(1-t-a-2t=a+t\). For each edge crossing
between the two groups remove one lighter endpoint, breaking
ties arbitrarily. The total removed mass is at most \(t/2\)
by the choice of edge weights. Both groups still have mass
at least \(a\), but no edge joins them, a contradiction.
This proves the claim in the original, unnormalized masses.

\emph{The operator.}
On \(\ell^2(U,m)\) use the weighted Laplacian with form
\[
     \mathcal E(f)=\sum_{xy}c_{xy}\abs{f(x)-f(y)}^2 ,
\]
where each unoriented edge is counted once. The weighted
degree is at most \(D m_x\), so the norm is at most \(2D\).
For nonnegative \(g\) supported on at most half the mass,
apply \eqref{eq:cut} to the superlevel sets of \(g^2\) and
integrate. Cauchy--Schwarz gives
\[
 h\norm{g}_2^2\le\sum_{xy}c_{xy}\abs{g(x)^2-g(y)^2}
          \le \mathcal E(g)^{1/2}\sqrt{2D}\,\norm{g}_2.
\]
For a real function subtract a weighted median and apply this
to the two parts. Their energies sum to at most the original
energy since their edge differences have opposite signs or
vanish. The sum of their squared norms dominates the squared
distance from the constants. Applying this to real and
imaginary parts proves the gap \(h^2/(2D)\) off constants.
The assertion is vacuous on that complement for a singleton.
Conjugate by \(f(x)\mapsto\sqrt{m_x}f(x)\) to counting measure.
This gives \eqref{eq:uniform} with \(H=D_{R+4}\), since
\(w_n(x)=\sqrt{m_x/m(U)}\) and \(m(U)\ge t\).
\end{proof}

%% file: kernels.tex
\section{A projection in a continuous translation algebra}
\label{sec:kernels}

Let \(G\) act by left translation in every coordinate of
\(\prod_n C_0(G)\), the bounded product. We only use
translation-invariant subalgebras on which this action is
strongly continuous. Fix left Haar measure \(dx\) and write
\(\Delta\) for the modular function with convention
\[
       |Ea|=\Delta(a)|E|,\qquad d(y^{-1})=\Delta(y)^{-1}dy.
\]
In this section \(|E|\) is Haar measure. Put
\(\mathcal H=L^2(G,dx)\) and \(I=\bigoplus_n C_0(G)\).

\subsection{Two regular representations}

Let \(B\subset\prod_n C_0(G)\) be a separable algebra as
above containing \(I\), with action \(\alpha\). Write
\(q:B\to B/I\) for the quotient. Coordinate evaluation
after crossing gives
\begin{equation}
\label{eq:regular}
 \pi_n:B_r\longrightarrow C_0(G)\rt G=\Kc(\mathcal H),
 \qquad
 (\pi_n(f)\xi)(x)=\int_G f(s)_n(x)\xi(s^{-1}x)\,ds
\end{equation}
for \(f\in C_c(G,B)\). The translation identification is
Green imprimitivity in its free transitive case: the integrated
continuous compactly supported kernels give the compact
operators, including rank-one kernels with both vectors in
\(C_c(G)\). In fact the \(\pi_n\) are jointly faithful.
The point evaluations at all \((n,x)\) are faithful on
\(B\), and the corresponding regular representations use
the diagonal entries \(b_n(tx)\) in variable \(t\). They are
obtained from \(\pi_n\) by conjugation by the unitary
\begin{equation}
\label{eq:right}
            (R_x\xi)(t)=\Delta(x)^{1/2}\xi(tx),
\end{equation}
which commutes with left translations.
In these representations \(I_r=\bigoplus_n\Kc(\mathcal H)\).

We will need the converse to a localization estimate.
For \(\phi\in C_c(G)\) let \(M_\phi\) denote multiplication
on the standard Hilbert \(B\)-module \(L^2(G)\otimes B\),
and \(\Lambda_B\) its regular representation of \(B_r\).

\begin{lem}
\label{lem:compression}
For \(p\in B_r\) one has
\[
     M_\phi\Lambda_B(p)M_\phi\in\Kc(\mathcal H)\otimes B.
\]
If \(q_r(p)=0\), this compression belongs to
\(\Kc(\mathcal H)\otimes I\). If every \(\pi_n(p)\) is a
rank-one projection onto a unit vector \(\xi_n\), then
\begin{equation}
\label{eq:mass}
 q_r(p)=0\quad\Longleftrightarrow\quad
  \sup_{x\in G}\norm{\one_{Cx}\xi_n}_2^2\longrightarrow0
          \quad(C\subset G\text{ compact}).
\end{equation}
\end{lem}

\begin{proof}
For \(f\in C_c(G,B)\) the compressed operator has kernel
\[
     \phi(t)\,\alpha_{t^{-1}}\big(f(tu^{-1})\big)
                  \,\phi(u)\Delta(u)^{-1}.
\]
This is a continuous \(B\)-valued kernel of compact support.
On a fixed compact neighborhood of the support approximate it
uniformly by sums of separated continuous functions times
elements of \(B\), using scalar cut-offs. An error bounded by
\(\varepsilon\) on \(C'\times C'\) gives operator norm at
most \(\varepsilon |C'|\), by a faithful representation of
\(B\) and Cauchy--Schwarz. Passing to norm limits proves the
first assertion. Applying \(1\otimes q\) gives the analogous
compression over \(B/I\). The kernel of \(1\otimes q\) here
is \(\Kc(\mathcal H)\otimes I\), as follows by compressing
to increasing finite matrix corners.

The evaluation of the compression at \((n,x)\), for \(\phi\)
real, has norm \(\norm{\phi R_x\xi_n}_2^2\).
If \(q_r(p)=0\), these norms go to zero uniformly in \(x\).
Take \(0\le\phi\le1\) equal to one on \(C\).
By \eqref{eq:right} the norm squared dominates the required
mass on \(Cx\). Conversely the right side of \eqref{eq:mass}
implies uniform decay for each such compression by taking
\(C=\supp\phi\). Its coordinates thus form a norm-null
sequence of compact-operator-valued \(C_0\)-functions, so
it belongs to \(\Kc(\mathcal H)\otimes I\).
All these compressions of \(\Lambda_{B/I}(q_r(p))\) are zero.
Taking a cut-off approximate identity gives \(q_r(p)=0\)
by faithfulness. There is no evaluation of an arbitrary
crossed-product element at the identity of a nondiscrete group.
\end{proof}

\subsection{Realizing the separated matrices}

\begin{prop}
\label{prop:realize}
From \eqref{eq:uniform} one obtains a rank-one ghost in some
\(B_r\) as in Theorem~\ref{thm:ghost}. For any prescribed
pairwise disjoint infinite subsets \(J_k\subset\N\), one can
in the same \(B_r\) realize its restrictions to the \(J_k\)
as mutually orthogonal projections \(p_k\) with \(q_r(p_k)=0\).
\end{prop}

\begin{proof}
Choose \(u\in C_c(G)\) of \(L^2\)-norm one with support
\(U\) in the open radius \(1/3\) ball about the identity.
For \(a\in U_n\) let
\[
 u_a(x)=\Delta(a)^{-1/2}u(xa^{-1}),\qquad
                    W_ne_a=u_a.
\]
These are unit vectors with disjoint supports \(Ua\), so
\(W_n:\ell^2(U_n)\to\mathcal H\) is an isometry. For a
compact \(C\subset G\) every \(1\)-separated subset of \(Cx\)
has at most \(P(C)\) points, with \(P(C)\) independent of \(x\),
by right translation to \(C\). The unit vectors \(\xi_n=W_nw_n\)
satisfy
\begin{equation}
\label{eq:small}
 \sup_x\norm{\one_{Cx}\xi_n}_2^2
 \le P(U^{-1}C)\,\max_{a\in U_n}\abs{w_n(a)}^2
                      \longrightarrow0 .
\end{equation}

To represent the matrix units, put for \(h\in H\)
\begin{equation}
\label{eq:haar}
 F_h(s,z)=\Delta(h)^{-1/2} u(z)
          \overline{u(s^{-1}zh)}\,\Delta(s^{-1}zh).
\end{equation}
These functions are jointly continuous in \(h,s,z\), supported
where \(z\in U\) and \(s\in UHU^{-1}\).
For \(h=ab^{-1}\), \(z=xa^{-1}\), \(y=s^{-1}x\) we have
\[
      F_{ab^{-1}}(s,xa^{-1})
             =\Delta(y)u_a(x)\overline{u_b(y)} .
\]
Indeed \(s^{-1}zh=yb^{-1}\), and the two modular factors in
\eqref{eq:haar} combine to
\(\Delta(y)/\sqrt{\Delta(a)\Delta(b)}\).
In \eqref{eq:regular} we have \(s=xy^{-1}\), so
\(ds=\Delta(y)^{-1}dy\). The integrated operator is precisely
\(\xi\mapsto u_a\langle u_b,\xi\rangle\). No bound on the
individual numbers \(\Delta(a)\) is required.

Write \(t_{ab}^n=(T_n-1)_{ab}\). For \(J=\N\) or \(J=J_k\)
define the sequence of coefficients
\begin{equation}
\label{eq:kernel}
 c^J(s)_n(x)=\one_J(n)
       \sum_{\substack{a,b\in U_n\\ab^{-1}\in H}}
                    t_{ab}^n F_{ab^{-1}}(s,xa^{-1}).
\end{equation}
The absolute row sums are bounded by \(M_0=(M+1)P(H^{-1})\),
since the contributing columns in row \(a\) lie in \(H^{-1}a\).
For each \(x\) at most one row is active. Thus the sequence
is bounded uniformly, has each entry in \(C_0(G)\) and
is norm continuous in \(s\): the difference for \(s,s'\) is
bounded by
\[
                 M_0\sup_{h,z}\abs{F_h(s,z)-F_h(s',z)}.
\]
For translation, the union of the rows at \(x\) and \(g^{-1}x\)
has at most two members. Consequently
\[
 \norm{\alpha_g c^J(s)-c^J(s)}
 \le 2M_0\sup_{h,z}\abs{F_h(s,g^{-1}z)-F_h(s,z)}.
\]
This tends to zero as \(g\to e\) uniformly in \(s\), by joint
continuity on compact sets. For \(g\) in a compact identity
neighborhood \(V\), only \(z\in U\cup VU\) need be considered.

Take \(B\) generated by \(I\) and all translates of all
\(c^J(s)\). Each generating family is a continuous image
of \(G\times G\) by the two estimates. There are countably
many masks and \(I\) is separable. Continuous-orbit elements
form a closed invariant subalgebra, so \(B\) is a separable
commutative \(G\)-algebra. This step is necessary since translation
on the whole bounded product need not be strongly continuous.

Now \(c^J\in C_c(G,B)\). Let \(L^J\) be one plus its integrated
element, in the unitization of \(B_r\). On a selected coordinate
it acts by \(T_n\) on the image of \(W_n\) and by the identity
on the orthogonal complement. It acts by the identity on all
other coordinates. By joint faithfulness and the common bounds
in \eqref{eq:uniform}, its spectrum lies in
\(\{0\}\cup[\min(1,\delta),\max(1,M)]\). Hence its kernel
projection belongs to \(B_r\), since the scalar value of
\(L^J\) is one. For \(J=\N\) the coordinate projections have
ranges \(\C\xi_n\). Equations \eqref{eq:mass} and \eqref{eq:small}
show the projection is killed by \(q_r\). For \(J_k\) we
obtain subprojections supported on the selected coordinates,
as asserted.
\end{proof}

\subsection{The converse and the endpoint}

\begin{proof}[Proof of Theorem~\ref{thm:ghost}]
Propositions~\ref{prop:prune} and~\ref{prop:realize} prove
the forward assertion. Given a rank-one ghost \(p\), let
\(\xi_n\) be unit coordinate range vectors and set
\(\mu_n(E)=\norm{\one_E\xi_n}_2^2\). These probabilities
satisfy \eqref{eq:diffuse} by Lemma~\ref{lem:compression}.
Fix \(a>0\) and approximate \(p\) in reduced norm within \(a\)
by \(f\in C_c(G,B)\). Let \(K\) contain its group support,
the inverse support and \(e\), symmetrically and compactly.
If \(E\cap KF=\varnothing\), then
\(\one_E\pi_n(f)\one_F=0\) by left translation in
\eqref{eq:regular}. Thus
\[
      \sqrt{\mu_n(E)\mu_n(F)}
       =\norm{\one_E\pi_n(p)\one_F}
       \le\norm{p-f}_r<a .
\]
This proves \eqref{eq:contact} for one sequence at all
positive thresholds with a threshold-dependent compact set.

For \(a=1/2\), uniform measures on intervals of odd length
tending to infinity in \(\Z\) satisfy \eqref{eq:diffuse}
and \eqref{eq:contact} with \(K=\{0\}\): each of the two
sets must contain strictly more than half the points.
Nevertheless no diffuse sequence on \(\Z\) satisfies
\eqref{eq:contact} at any fixed \(a<1/2\), \(a>0\).
Indeed for \(K\subset[-R,R]\), \(R\) an integer, let \(j_n\)
be the first integer whose cumulative mass is at least \(1/2\).
The sets \((-\infty,j_n]\) and \((j_n+R,\infty)\) have masses
at least \(1/2\) and \(1/2-\mu_n([j_n,j_n+R])\), respectively.
The latter lower bound tends to \(1/2\), yet the sets are
separated by more than \(R\). The converse just proved
excludes the ghost in this example.
\end{proof}

\begin{rem}
Requiring the \emph{same} compact set \(K\) at all thresholds
would be too strong. Color the countable net graph of
Proposition~\ref{prop:prune} greedily using \(D+1\) colors.
A color has mass at least \(1/(D+1)\). Once all atoms have
mass below \(b=1/(3(D+1))\), take centers of this color up
to a mass in \([b,2b)\). The remainder of that color has
mass at least \(b\). Their inverse images are separated for
the proposed \(K\). Also, the sequence delivered by the proof
need not be the original one: the pruning discards some mass.
\end{rem}

%% file: induction.tex
\section{Changing the group or the measure}
\label{sec:inheritance}

For maps of finite vertex sets \(V_n\) with \(\abs{V_n}\to\infty\)
into a discrete group, uniform decay on translates of finite sets
is equivalent to
\(\sup_g\abs{f_n^{-1}(\{g\})}=o(\abs{V_n})\).
Indeed a translate of a fixed finite set costs at most its
cardinality times the largest point fiber. In a nondiscrete
group even injectivity alone need not suffice. Map the
vertices injectively into \([0,1]\subset\R\). All edge
displacements lie in \([-1,1]\), but a single compact set
carries the entire mass.

\begin{prop}
\label{prop:weak}
Let \(V_n\) be the vertex sets of finite connected graphs
of increasing orders tending to infinity, degrees at most \(d\)
and unnormalized Laplacian gap at least \(\delta>0\) off
the constants. Suppose there are maps \(f_n:V_n\to G\) with
\[
 f_n(x)f_n(y)^{-1}\in S\quad(x\sim y),\qquad
       \sup_{g\in G}\frac{\abs{f_n^{-1}(Cg)}}{\abs{V_n}}
             \longrightarrow0
                \quad(C\subset G\text{ compact}),
\]
where \(S\) is one compact set. Then the measures of
Theorem~\ref{thm:ghost} exist.
\end{prop}

\begin{proof}
Fix \(0<a<1/2\) and take the image laws of uniform probability. Enlarge \(S\)
symmetrically to contain \(e\). On the original graphs the
operators \(1-\Delta_n/(2d)\), with \(\Delta_n\) the graph
Laplacian, are positive contractions since
\(\norm{\Delta_n}\le2d\). They fix the constants and contract
the orthogonal complement by at most \(1-\delta/(2d)\).
Choose \(l\) so their \(l\)-th powers differ in norm from
the projection on constants by less than \(a\), uniformly in
\(n\). Finite initial singleton graphs can be omitted.
If two sets have image mass at least \(a\), compression of
the constant projection between the two inverse images has
norm at least \(a\). The same compression of the \(l\)-th
power cannot vanish. A path of length at most \(l\) thus joins
the inverse images and gives \eqref{eq:contact} with \(K=S^l\).
\end{proof}

\begin{cor}
\label{cor:subgroup}
Suppose a closed subgroup \(H\le G\) has compact normal
subgroup \(K\) with \(H/K=\Gamma\) discrete. Suppose
\(\Gamma\) admits the maps in Proposition~\ref{prop:weak}.
Then \(G\) admits such maps. In particular one may use
\(G=\Gamma\times\R\), which has no compact open subgroup.
\end{cor}

\begin{proof}
For \(\pi:H\to\Gamma\) choose an arbitrary section of sets and
compose with the given placements. The lifted displacements
lie in \(\pi^{-1}(S)\), compact as a finite union of translates
of \(K\). For a compact \(C\subset G\), whenever \(Cg\)
meets \(H\) choose \(x\in Cg\cap H\). Then
\[
              Cg\cap H\subset (CC^{-1}\cap H)x .
\]
Apply the local bound on \(\Gamma\) to the finite set
\(\pi(CC^{-1}\cap H)\). The assertion about the product
follows since a compact open subgroup would project to a
compact open subgroup of \(\R\).
\end{proof}

For a concrete example take the finitely generated discrete
group of \cite[Proposition~10.1, \S11 and Corollary~12.2]{FreeActions}.
There the \emph{same} graphs are connected and \(6\)-regular,
with \(\abs{V_n}\to\infty\) and gap at least \(1/120{,}000\)
off the constants. Their vertex injections use one finite set
of left steps. For a finite \(C\) the mass on \(Cg\) is bounded
by \(\abs C/\abs{V_n}\), uniformly in \(g\). Thus
Proposition~\ref{prop:weak} applies. The growth of the orders is
essential: repeating a fixed finite graph would not suffice.

Alternatively, suppose a discrete group with a proper compatible
right-invariant metric admits a uniform coarse embedding of
bounded-degree expanders of orders tending to infinity, as in
\cite[\S9.2]{GJV}. For a left-invariant metric first invert
the images and use the corresponding right-invariant metric.
Upper control bounds all edge displacements. The inverse image
of a translate of a fixed finite set has uniformly bounded
diameter by lower control, hence uniformly bounded cardinality
by the degree bound. This gives the required decay. Neither
graph construction enters the proof of Theorem~\ref{thm:ghost}.

\begin{prop}
\label{prop:coarse}
If \(G_1\) coarsely embeds in \(G_2\) for compatible proper
right-invariant metrics, the existence of the measures passes
from \(G_1\) to \(G_2\).
\end{prop}

\begin{proof}
Use on \(G_1\) the countably supported laws \(z_*\mu_n\) in
the first paragraph of Proposition~\ref{prop:prune}. Their
two large sets meet within distance \(R+4\); for intersecting
sets the assertion is immediate. Push them forward under the
coarse embedding. Uniform upper control gives a single bound
on the distance of the witnessing points in \(G_2\). Preimages
of all balls of any fixed radius have uniformly bounded
diameter by the lower control. Each nonempty one lies in a ball
of uniformly bounded radius in \(G_1\), giving uniform decay
of its mass. The starting laws are on a countable set, so no
measurability of the embedding on the whole space is needed.
\end{proof}

\begin{rem}
A coarse embedding need not be a homomorphism. We transfer
the measure condition and construct the coefficient on the
new group, without using a map of reduced group algebras.
\end{rem}

%% file: probability.tex
\part{A compact free action}
\label{part:free}

\section{A free factor with invariant probability}
\label{sec:probability}

To compactify the spectrum of an algebra while retaining
freeness, we will use the following construction. We include
the invariant probability, as an action on a compact space
need not admit one in general.

\begin{prop}
\label{prop:free-law}
Every second countable locally compact group \(G\) has a
nonempty compact metrizable free \(G\)-space carrying an
invariant Borel probability.
\end{prop}

\begin{proof}
Here we use a proper compatible \emph{left}-invariant metric
\(d\), so that translating a configuration preserves all its
mutual distances. Fix \(0<r<R\). Cover the closed \(R\)-ball
at \(e\) by \(N\) open balls of radius \(r/3\).
Any set with distances greater than \(r\) has at most \(N\)
points in any closed \(R\)-ball. Set \(m=N+1\).

Consider \(m\)-tuples of closed sets \(F_1,\ldots,F_m\) in
\(G\), subject to
\begin{equation}
\label{eq:packing}
\begin{split}
 x,y\in F_j,\ x\ne y &\ \Longrightarrow\ d(x,y)\ge R,\\
 \bigcup_j F_j &\ \text{meets every closed ball of radius }r.
\end{split}
\end{equation}
An individual color may be empty. Use the Fell topology on
closed sets: equivalently adjoin the point at infinity to
each set and use the compact hyperspace of \(G^+\), adding
an isolated point for compact \(G\). This hyperspace of sets
containing infinity is compact metrizable. The first condition
is closed since a violation is witnessed by two disjoint open
hit sets at pairwise distances less than \(R\). The second
is closed since hitting a fixed compact ball is closed, and
there are finitely many colors. Left translation is jointly
continuous: translations extend to the compactification
fixing infinity, and inverse translates of a compact set
by a compact set of group elements remain in a compact set.
Denote this compact space of tuples by \(Y(r,R)\).

To put an invariant law on \(Y(r,R)\) take independent rounds
of Poisson random counting measures with left Haar intensity
\(\lambda\). We only use the usual count law on Borel sets of
finite measure and independence for disjoint sets. Such a
process can be obtained by partitioning \(G\) into countably
many sets of finite positive measure up to a null set,
sampling independent Poisson counts of the respective means,
and sampling the indicated numbers of independent points
according to normalized measure on each piece. The multinomial
formula for the choices on a piece gives independent Poisson
counts on disjoint subsets. Summing the independent counts
gives the required law, invariant by uniqueness on count
events. These measures are locally finite almost surely by a
countable compact exhaustion.

In round \(k\) accept a point \(x\) of that round precisely if
the same round has just one point in the closed \(R\)-ball
about \(x\), counting multiplicities, and no earlier accepted
point lies in the closed \(r\)-ball about \(x\). Give it the
least color unused by earlier accepted points within distance
\(R\). At most \(N\) such points exist by induction. Points
accepted in one round have mutual distances greater than
\(R\), so simultaneous coloring is possible. The union over
all rounds has mutual distances greater than \(r\) and is
locally finite by compact packing. The color classes are
therefore closed, with the first property of \eqref{eq:packing}.
In particular the rule works also for counting Haar measure,
when a proposal may have multiplicity greater than one.

For measurability, the tests at \(x\) integrate Borel kernels
\(\one_{\{d(x,y)\le b\}}\) against the current and preceding
counting measures. Integration of a nonnegative jointly
measurable function against a random counting measure is
measurable by the simple function and monotone class
arguments. Thus each new color count is measurable by
induction, integrating the selection indicator against the
current measure. Countable sums give the final open hit
events. Missing a compact set is equivalent, for a closed
set, to missing some open \(1/l\)-neighborhood of it.
This gives the Fell measurability. Every rule commutes with
left translation.

For the covering property fix \(t\) in a countable dense set
and rational \(\varepsilon>0\). Write \(U=B(t,\varepsilon)\)
and \(C=\overline B(t,R+\varepsilon)\).
In each round, independently of other rounds, the probability
of exactly one point in \(U\) and no other in \(C\) is
\[
             \lambda(U)e^{-\lambda(C)}>0.
\]
Here \(\lambda(C)<\infty\) by properness of the metric.
Eventually such a round occurs almost surely. The point
passes its same-round test. It is accepted or an earlier
point was accepted within \(r\) of it. Hence the final union
lies at distance at most \(r+\varepsilon\) from \(t\).
Take the countably many conditions together. By continuity
of distance to the union, every point of \(G\) is at distance
at most \(r\); the bound is attained by closedness and
properness. This proves the second property almost surely.
The law obtained is an invariant probability on \(Y(r,R)\).

Finally take
\begin{equation}
\label{eq:probproduct}
              Y=\prod_{n\ge1} Y(1/n,n+2)
\end{equation}
with the product probability. If \(g\ne e\) fixed a tuple,
choose a point \(x_n\) in one of its colors within \(1/n\)
of \(e\) at scale \(n\). Then \(gx_n\) is a different point
of the same color, so \(d(x_n,gx_n)\ge n+2\).
But the left hand side tends to \(d(e,g)\). This contradiction
proves freeness on the entire compact space, not just almost
sure freeness.
\end{proof}

%% file: compactification.tex
\section{One family of projections and its corners}
\label{sec:masks}

Let \(G\) satisfy the measure condition of Theorem~\ref{thm:ghost}.
Use a single rank-one ghost \(p\in B_r\) and fix pairwise disjoint
infinite \(J_k\subset\N\), \(k\ge1\). We will allow ourselves to
enlarge \(B\) before forming the extension \eqref{eq:two}.
This will also be useful for testing winding numbers.

\begin{lem}
\label{lem:masks}
One can choose \(B\) and \(p\) so that \(B_r\) contains the
restrictions \(p_k\) of \(p\) to the coordinates \(J_k\), and
every unitary of \(p_k B_r p_k\) is connected to its unit by a path
of unitaries. The same is true for the corners at
\(z_k=(p_k,0)\) in \(C_{q_r}\).
\end{lem}

\begin{proof}
Initially identify \(pB_rp\) with a unital subalgebra of
\(\ell^\infty(\N)\): in each coordinate compression to
\(\pi_n(p)\) gives one scalar, and the coordinate
representations are jointly faithful. It is separable.
Choose a countable Boolean algebra \(\mathcal B\) of subsets
of \(\N\) containing all the \(J_k\) such that
\[
            A_{\mathcal B}=
   \overline{\operatorname{span}}\{\one_J:J\in\mathcal B\}
                           \supseteq pB_rp .
\]
Indeed, approximate each member of a countable dense family
of scalar sequences by finite-valued sequences to arbitrary
accuracy and take all the level sets as additional generators.

Enlarge \(B\) to the closed span of \(\one_J b\) for
\(J\in\mathcal B\), \(b\in B\), denoted for the moment by \(B'\).
Each mask is constant in the group variable, so \(B'\)
is still separable, commutative and strongly continuous.
In the coordinate representations \(B'_r\) is the closed
span of \(\one_J x\) for \(x\in B_r\). Indeed multiplication
of coefficients by a mask gives these coordinate restrictions
on \(C_c(G,B)\); conversely finite sums with masked coefficients
are dense by uniform approximation on compact supports.

Consequently \(p B'_r p=A_{\mathcal B}\) in the scalar
identification. One inclusion follows by compression of
the spanning elements, the other from the restrictions
\(\one_J p\). The quotient still kills \(p\), by naturality
of the map from \(B/I\) to \(B'/I\), and hence kills all
the \(p_k=\one_{J_k}p\). Each corner is a restriction of
\(A_{\mathcal B}\). Its unitaries are norm limits of unitaries
constant on finite partitions, by approximating and then
normalizing the entries. These are path connected to the unit
by changing their finitely many phases. A sufficiently close
unitary connects to the approximation by the continuous
logarithm of their ratio. Rename \(B'\) as \(B\). Lastly
evaluation identifies \(z_k C_{q_r} z_k\) with \(p_k B_r p_k\):
compression annihilates the path coordinate, and every
\(p_k b p_k\) has the lift \((p_k b p_k,0)\).
\end{proof}

\subsection{The rank test for an auxiliary coefficient}

Use \eqref{eq:two} with \(I=\bigoplus_n C_0(G)\) and the
enlarged \(B\). Put \(E=F\oplus\Sigma F\).
For a separable \(G\)-algebra \(D\) write \(M[D]=M\otimes D\)
with diagonal action and
\(\epsilon_i:K_i(D^G)\to K_i(D)\) for the map from the fixed
subalgebra.

\begin{prop}
\label{prop:tensor}
For all \(D\) we have
\[
 \Top_*(E[D])=0,\qquad K_*(E[D]\rtimes_\nu G)=0
                                      \quad(\nu\text{ exact}).
\]
For either \(i\) and in both degrees \(b\) there are maps
\begin{equation}
\label{eq:tensor}
 \Psi_{i,b}:\bigoplus_{k\ge1} K_i(D^G)
                       \longrightarrow K_b(E[D]\rt G),\qquad
       \ker\Psi_{i,b}\subseteq\bigoplus_{k\ge1}\ker\epsilon_i .
\end{equation}
\end{prop}

\begin{proof}
The extension \(I\to B\to Q\) remains exact on spatial
tensoring by arbitrary \(D\): it is restriction of \(D\)-valued
continuous functions to a closed subset with kernel the
functions vanishing there, and scalar extension of functions
gives dense, hence full, range. The cone of a tensored map is
the tensor of its cone. To see surjectivity of the isometric
inclusion, lift the first coordinate by the linear path
\((1-t)f(a)\), first on elementary tensors, and use the
suspended ideal for the remainder. Thus \(F[D]\) is the double
cone of the tensored extension. Proposition~\ref{prop:cone}
and suspension give both vanishings.

For every \(M\) the fixed algebra gives a natural map
\[
         M_r\tens D^G\longrightarrow (M[D])_r
\]
by the trivial-action regular product formula followed by
reduced inclusion. For \(v\in K_i(D^G)\) let \(Z_k(v)\)
be the image of \([z_k]\boxtimes v\) by this map for \(C\).
Evaluate in \((B[D])_r\) and then in coordinate \(n\).
The action \(\beta\) on \(D\) is removed from the diagonal
action on \(C_0(G,D)\) by the change of variables
\(f(x)\mapsto\beta_{x^{-1}}f(x)\). This is an isometric
isomorphism by strong continuity, and does not change entries
from \(D^G\). Hence, using
\[
     C_0(G,D)\rt G\simeq\Kc(\mathcal H)\otimes D ,
\]
the tested class is precisely \(\one_{J_k}(n)\epsilon_i(v)\).
Indeed the coordinate of \(p_k\) is rank one on \(J_k\), and
we use naturality of the exterior product and stability, also
for nonunital \(D\) and odd \(v\).

If \(\ell\sum_k Z_k(v_k)=0\) for a finite sum, the tensored
version of \eqref{eq:loop} puts the sum in the image of
\(K_i((I[D])_r)\). In the same coordinate tests that image
has finite support by the \(c_0\)-sum formula. As the \(J_k\)
are disjoint and infinite, each \(\epsilon_i(v_k)\) is zero.
Include the classes \(\ell Z_k(v_k)\) in the first summand of
\(E[D]\) for degree \(i+1\), or suspend them into the second
summand for degree \(i\), to obtain \eqref{eq:tensor}.
\end{proof}

\section{The open and compact actions}
\label{sec:actions}

\begin{proof}[Proof of Theorem~\ref{thm:free}]
Let \(\Omega\) be the spectrum of \(E\), and \(Y\) as in
\eqref{eq:probproduct}. Put
\begin{equation}
\label{eq:X}
             Z=\Omega\times Y,\qquad X=\Omega^+\times Y .
\end{equation}
Here \(\Omega\) is locally compact second countable and
noncompact. Indeed taking \(D=\C\) in
Proposition~\ref{prop:tensor} shows \(F\ne0\), and the
spectrum of its suspension is a nonempty product with the
open interval, open and closed in \(\Omega\). The action
extends to the one-point compactification fixing infinity:
as in Proposition~\ref{prop:free-law}, inverse translates
of a compact set by a compact group-element range lie in a
compact set. Thus \(X\) is compact metrizable, both actions
are free, and the probability on \(Y\) gives an invariant
probability supported on \(\{\infty\}\times Y\).

Put \(D_Y=C(Y)\otimes D\) and \(D_X=C(X)\otimes D\).
Restriction to the closed slice has an equivariant section
by projection onto \(Y\), with ideal
\(E[D_Y]=C_0(Z)\otimes D\). This split extension remains
exact after reduced crossing: approximate a kernel element
by sections in \(C_c(G,D_X)\), and subtract the section of
their images under restriction. The adjusted terms converge
to the same element and have coefficients in the ideal.
By split exactness and naturality, with
\(\Def_i(A)=\coker\mu_i(A)\), we obtain
\begin{align}
 \Top_i(D_X)&\simeq\Top_i(D_Y),\notag\\
 \Ana_i(D_X)&\simeq\Ana_i(D_Y)\oplus\Ana_i(E[D_Y]), \label{eq:split}\\
 \Def_i(D_X)&\simeq\Def_i(D_Y)\oplus\Ana_i(E[D_Y]). \notag
\end{align}
We used the zero source of Proposition~\ref{prop:tensor}.
At an exact completion the ideal has zero analytic groups.
Thus every class of the exact target comes from the section
and its image under reduction has zero component in the
second summand of \eqref{eq:split}.

A fixed class in \(K_i(D^G)\) whose ordinary image has
infinite order retains this property for \(D_Y\): take
constant functions and then use ordinary evaluation at any
point of \(Y\) as a left inverse. In particular this works
for the unit under the hypothesis in the theorem. Applying
\eqref{eq:tensor} to \(D_Y\) gives a copy of
\(\bigoplus_{k\ge1}\Z\) in the ideal in each degree, and hence
in both cokernels. Nonzero finite combinations do not lift
from any of the indicated exact completions. Countability of
the \(K\)-groups of the separable reduced targets gives the
opposite dimension bound. Indeed at every matrix level in
the unitization the projection and unitary spaces are second
countable and their homotopy classes are open. Pass to all
sizes, stabilization, differences and the unitization kernel.
The last assertion about traces and windings is proved below.
\end{proof}

\subsection{The two circle variables}

For a continuous homomorphism \(h:G\to\Z\) and any
\(G\)-algebra \(A\) put
\[
    \gamma_\zeta(f)(s)=\zeta^{h(s)}f(s)
        \qquad(f\in C_c(G,A),\ \zeta\in\cir).
\]
These automorphisms of \(A_r\) are implemented in the regular
representation by diagonal characters. They form a point-norm
continuous action by compact support and density, giving
\(\gamma:A_r\to C(\cir,A_r)\). Define \(W_h\) as its map
on \(K_i\) followed by projection to the second summand in
\[
       K_i(C(\cir,A_r))\simeq K_i(A_r)\oplus K_{i-1}(A_r)
\]
given by evaluation at \(1\), constants and suspension.
In particular a constant family has zero winding.
These maps are natural under equivariant homomorphisms.
The formula respects both coordinate identifications in
Lemma~\ref{lem:cones}. The \(\zeta\)-variable here is
independent of the path variable in either cone.

\begin{prop}
\label{prop:invisible}
Use the classes of Theorem~\ref{thm:free} obtained from
\([1_D]\), denoting the odd loops by \(b_k\) and their even
suspensions in the other summand by \(a_k\). In either reduced
target, for every continuous \(h:G\to\Z\) and every bounded
positive trace \(\theta\),
\[
                W_h(b_k)=0,\qquad \theta_*(a_k)=0.
\]
\end{prop}

\begin{proof}
First work in \(C_r=C_{q_r}\) with \(z=z_k\). The circle of
projections \(\zeta\mapsto\gamma_\zeta(z)\) is equivalent
to the constant projection \(z\) over the circle. Indeed lift
the path \(t\mapsto\gamma_{\exp(2\pi it)}(z)\), \(0\le t\le1\),
to unitaries \(v(t)\) of the unitization with \(v(0)=1\)
and \(v(t)zv(t)^*=\gamma_{\exp(2\pi it)}(z)\).
Subdivide into intervals on which the projections differ in
norm by less than one. For nearby projections \(p,q\) the
polar unitary of \(qp+(1-q)(1-p)\) depends continuously on
the pair and conjugates \(p\) to \(q\); this gives the lift
successively. At \(1\) the unitary commutes with \(z\).
By Lemma~\ref{lem:masks} choose a path \(w(t)\) of unitaries
in \(z C_r z\) from \(z\) to \(zv(1)^*z\). The partial
isometries \(v(t)w(t)\) have both endpoints equal to \(z\),
initial projection \(z\) and final projections the given loop.
This proves
\[
        \gamma_*[z_k]=[\text{constant }z_k]
                       \quad\text{in }K_0(C(\cir,C_r)).
\]
Suspension in the cone variable and inclusion into \(F_r\)
therefore send this class to a constant \emph{class} in
the character variable. In particular \(W_h\ell[z_k]=0\);
the argument need not make the projection representative
pointwise fixed. The unit product in \eqref{eq:tensor}
is induced by \(x\mapsto x\otimes1_{D_Y}\) followed by
inclusion. These equivariant maps and the inclusion of the
open coefficient in the compact one commute with the
character action. This proves the assertion for \(b_k\).

For any algebra \(M\), every bounded positive trace on
\(\Sigma M\) pairs to zero with \(K_0(\Sigma M)\).
In a matrix algebra over the unitization take a projection
\(p(t)\) with common scalar endpoint \(p_0\). Traverse it
on a nondegenerate closed subinterval \(J\subset(0,1)\)
by linear rescaling, setting it equal to \(p_0\) elsewhere.
The resulting \(p_J\) is homotopic to \(p\) by moving the
endpoints. The matrix extension of the trace takes the same
value on \(p_J-p_0\) for every \(J\), by extension to the
unitization. For arbitrarily many disjoint \(J\)'s the norm
of the sum of these differences is at most \(\norm{p-p_0}\).
Boundedness forces the common value to vanish. These
differences generate \(K_0(\Sigma M)\). Each \(a_k\) is the
image of such a class for \(M=F_r\); pull back \(\theta\)
to this suspension to finish the proof.
\end{proof}

The construction of \(B\), including its coordinate masks,
does not depend on \(h\). The conditions above therefore hold
simultaneously on the same families. The distinguishing
invariants are instead the coordinate images in \eqref{eq:tensor}
before passage through the second cone.

%% file: subject-index.tex
\begin{theindex}
\item \emph{assembly map}, \pageref{eq:assembly}
\subitem defect sequence, \pageref{eq:defect}, \pageref{eq:five}
\subitem finite-stage test, \pageref{cor:finite-stage}
\subitem proper coefficients, \pageref{sec:arrow}
\item \emph{averaging}, \pageref{eq:average}, \pageref{eq:fixed-model}
\indexspace
\item \emph{Borel probability}, \pageref{def:mass}
\item \emph{Bott periodicity}, \pageref{lem:dirac}
\indexspace
\item \emph{character}, \pageref{prop:invisible}
\item \emph{coarse embedding}, \pageref{prop:coarse}
\item \emph{compact kernel}, \pageref{cor:subgroup}
\item \emph{compact subgroup}
\subitem conjugacy, \pageref{lem:covergroups}, \pageref{lem:countable}
\subitem continuous tests, \pageref{eq:fixed-model}
\subitem maximal, \pageref{ex:maximal}
\item \emph{compression}, \pageref{lem:compression}
\item \emph{conductance}, \pageref{eq:cut}
\item \emph{corner}, \pageref{lem:masks}
\item \emph{countable list}, \pageref{thm:tests}, \pageref{prop:finite-fail}
\indexspace
\item \emph{diffuse measure}, \pageref{eq:diffuse}
\item \emph{Dirac morphism}, \pageref{rem:mn}
\item \emph{double cone}, \pageref{eq:two}
\indexspace
\item \emph{exact completion}, \pageref{lem:cones}, \pageref{eq:split}
\item \emph{excision}, \pageref{cor:excision}
\item \emph{expanders}, \pageref{prop:weak}
\newpage
\item \emph{Fell topology}, \pageref{eq:packing}
\item \emph{fixed algebra}, \pageref{eq:fixed-model}, \pageref{eq:tensor}
\item \emph{free action}, \pageref{prop:free-law}, \pageref{eq:X}
\indexspace
\item \emph{ghost projection}, \pageref{thm:ghost}, \pageref{prop:realize}
\item \emph{Green imprimitivity}, \pageref{eq:green}
\indexspace
\item \emph{Haar measure}, \pageref{sec:kernels}
\item \emph{homogeneous space}, \pageref{lem:dirac}
\indexspace
\item \emph{invariant probability}, \pageref{eq:probproduct}
\indexspace
\item \emph{locally zero coefficient}, \pageref{sec:compact-tensor}
\indexspace
\item \emph{mask}, \pageref{sec:masks}
\item \emph{modular function}, \pageref{eq:right}, \pageref{eq:haar}
\indexspace
\item \emph{Poisson process}, \pageref{prop:free-law}
\item \emph{proper support}, \pageref{lem:cover}, \pageref{lem:zero-limit}
\indexspace
\item \emph{rank}, \pageref{eq:regular}, \pageref{prop:tensor}
\indexspace
\item \emph{separation}, \pageref{eq:contact}, \pageref{prop:prune}
\item \emph{spectral gap}, \pageref{eq:uniform}
\indexspace
\item \emph{tangent bundle}, \pageref{lem:dirac}
\item \emph{telescope}, \pageref{eq:telescope}
\item \emph{tensor power}, \pageref{eq:arrow}
\item \emph{trace}, \pageref{prop:invisible}
\indexspace
\item \emph{winding}, \pageref{prop:invisible}
\end{theindex}